\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{tikz}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks,bookmarksnumbered,hyperfootnotes=false]{hyperref}
\hypersetup{
  pdftitle={Girth, Chromatic Number and Connectivity of Common and Strongly Common Graphs},
  pdfauthor={Hao Chen and Yupeng Lin},
  pdfkeywords={Common graphs, Ramsey multiplicity, girth, vertex connectivity}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\D}{\mathcal D}
\newcommand{\V}{\mathcal V}
\newcommand{\E}{\mathbb E}
\newcommand{\bx}{\boldsymbol{x}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\cut}{\square}
\newcommand{\op}{\mathrm{op}}
\newcommand{\geve}{g_{\mathrm{even}}}
\newcommand{\godd}{g_{\mathrm{odd}}}
\DeclareMathOperator{\girth}{girth}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\texttt{doi:#1}}}}
\definecolor{ink}{RGB}{24,62,94}
\definecolor{pine}{RGB}{15,101,99}
\definecolor{rust}{RGB}{147,68,34}

\title{Common and Strongly Common Graphs with Prescribed Girth, Chromatic Number and Connectivity} 
\author{Hao Chen\thanks{School of Mathematical Sciences, Soochow University,
Suzhou 215006, China. E-mail: \texttt{chenhao@suda.edu.cn}.}
\and
Yupeng Lin\thanks{School of Mathematical Sciences, University of Science and
Technology of China, Hefei, Anhui 230026, China.
Supported by the National Key Research and Development Program of China
(2023YFA1010201) and the National Natural Science Foundation of China
(Grant Nos.~125B2019 and 12125106). E-mail: \texttt{lyp\_inustc@mail.ustc.edu.cn}.}}
\date{}

\begin{document}
\maketitle
\vspace{-1.3em}

\begin{abstract}
A graph $H$ is \emph{common} if a uniformly random red-blue edge coloring
of $K_N$ asymptotically minimizes the number of monochromatic copies
of $H$. It is \emph{strongly common} if random coloring is asymptotically
optimal at every prescribed red edge density.
Answering a question of Ko and Lee, we construct a common graph of
girth $g$, chromatic number $r$ and vertex connectivity $k$ for all
$g,r\ge3$ and $k\ge1$. For every even $g\ge4$, we construct a strongly
common graph with these parameters for all $r\ge2$ and $k\ge1$.
\end{abstract}

\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}

\section{Introduction}\label{sec:intro}

How few copies of a graph $H$ can be monochromatic in a red-blue
edge coloring of the complete graph $K_N$? If $H$ has $m\ge1$ edges
and each edge of $K_N$ is independently colored red with probability
$p$ and blue otherwise, the expected proportion of monochromatic copies
is $p^m+(1-p)^m$. We call $H$ \emph{common} if the minimum proportion
tends to $2^{1-m}$ as $N\to\infty$. We call $H$ \emph{strongly common}
if, for every $p\in[0,1]$, the proportion is at least
$p^m+(1-p)^m-o(1)$ along every sequence of colorings with red edge
density tending to $p$ as $N\to\infty$.

For many years all known common graphs were $3$-colorable.
Hatami, Hladk\'y, Kr\'a\v{l}, Norine and Razborov~\cite{HHKNR}
proved that the wheel with a rim of length five is common.
Subsequently, Král, Volec, and Wei~\cite{KVW} achieved a breakthrough by constructing connected common graphs with arbitrarily large chromatic number. Ko and
Lee~\cite{KoLee} showed that the vertex connectivity can be made
arbitrarily large as well. Their construction introduces $4$-cycles,
so they asked whether the girth can also be made arbitrarily
large~\cite[Question~3.1]{KoLee}. See also Problem~27 in the
preprint version of~\cite{KVW}.

We determine all possible triples for both classes. All graphs are
finite and simple. Write $\girth(H)$ for the length of a shortest cycle
in $H$ ($\infty$ for a forest), $\chi(H)$ for its chromatic number
and $\kappa(H)$ for its vertex connectivity. Thus $\kappa(H)\ge k$
means that $H$ is $k$-connected, i.e., it has more than $k$ vertices
and remains connected after fewer than $k$ vertex deletions.

\begin{samepage}
\begin{theorem}\label{th:classification}
Let $g\ge3$, $r\ge2$ and $k\ge1$ be integers. Consider graphs $H$ with
\[
                 \girth(H)=g,\qquad \chi(H)=r,\qquad \kappa(H)=k .
\]
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item[(i)] There is such a common graph if and only if $g$ is even or $r\ge3$.
\item[(ii)] There is such a strongly common graph if and only if $g$ is even or $(r,k)=(3,2)$.
\end{enumerate}
\end{theorem}
\end{samepage}

Necessity in~\textup{(i)} follows since bipartite graphs have no odd
cycles. For~\textup{(ii)}, Chen and Ma~\cite{CM} proved that a graph
with a triangle and at least four edges cannot be strongly common.

\mbox{Versteegen}~\cite{V} proved more generally that a connected strongly
common graph whose shortest cycle has odd length must be an odd cycle.
Conversely, every odd cycle is strongly common by a theorem of Kim and
Lee~\cite{KimLee}. As odd cycles have chromatic number three and
vertex connectivity two, this settles~\textup{(ii)} for odd $g$.

Behague, Morrison and Noel~\cite[Questions~8.2 and~8.3]{BMN} asked
whether any non-bipartite graph other than an odd cycle is strongly
common and whether strongly common graphs can have arbitrarily large
chromatic number. Le~\cite{Le} showed that the disjoint union of an
even and an odd cycle is strongly common precisely when the even
cycle is shorter. A draft submitted by Noel~\cite{PP} proposes a
construction of strongly common graphs of arbitrarily large chromatic
number and connectivity. It replaces the ends of an edge by two large
independent sets of twins, creating $4$-cycles. Theorem~\ref{th:classification} answers both
questions affirmatively for every even girth.

\subsection{A quantitative form}\label{sec:quant}

For a graph $J$ with vertex set $V(J)$ and edge set $E(J)$, write
$v(J)=|V(J)|$ and $e(J)=|E(J)|$. A \emph{kernel} is a bounded symmetric
measurable function $U\colon[0,1]^2\to\mathbb R$. A \emph{graphon}
is a kernel taking values in $[0,1]$. All integrals use Lebesgue
measure unless otherwise specified, and we identify functions that
agree almost everywhere. The \emph{homomorphism density} of $J$ in
$U$ is
\[
 t(J,U)=\int_{[0,1]^{V(J)}}\prod_{xy\in E(J)} U(z_x,z_y)
                          \prod_{x\in V(J)}\dd z_x .
\]
For a graphon $W$ let $d_W(x)=\int_0^1 W(x,y)\dd y$ be its degree
function, $p=\int_0^1d_W(x)\dd x$ its edge density and $q=1-p$.
We regard a real number as a constant kernel when appropriate.
In the equivalent graphon formulation~\cite{BMN,Lovasz}, a graph $H$
with $m=e(H)\ge1$ is common if
$t(H,W)+t(H,1-W)\ge 2^{1-m}$ for every graphon $W$, and strongly
common if
\[
              t(H,W)+t(H,1-W)\ge p^m+q^m
\]
for every $W$. The second inequality implies the first by convexity.

Write $C_j$ for the cycle of length $j$. Let $\geve(H)$ and $\godd(H)$
denote the lengths of a shortest even cycle and a shortest odd cycle
in $H$, respectively, with value $\infty$ if no such cycle exists.
For even $\ell\ge4$ put
\[
 \D_\ell(W)=\int_0^1(d_W(x)-p)^2\dd x+t(C_\ell,W-p).
\]
The first term is the degree variance. The second is nonnegative and
vanishes precisely when $W=p$ almost everywhere, as we show in
Section~\ref{sec:paths}.

\begin{theorem}\label{th:main}
Let $r\ge2$, $k\ge1$ and $\ell\ge4$ be integers with $\ell$ even.
If $r=2$, set $h=\infty$. If $r\ge3$, let $h\ge3$ be any odd integer
satisfying $\ell\le 2h-2$. There is a graph $H$ with
\[
 \chi(H)=r,\qquad \kappa(H)=k,\qquad
 \geve(H)=\ell,\qquad \godd(H)=h
\]
such that, writing $m=e(H)$, we have for every graphon $W$
\begin{equation}\label{eq:main}
 t(H,W)+t(H,1-W)\ge
 \begin{cases}
 p^m+q^m+2^{-m}\D_\ell(W),&\ell<h,\\[2pt]
 2^{1-m}+2^{-m}\bigl(\D_\ell(W)+(p-\tfrac12)^2\bigr),&h<\ell .
 \end{cases}
\end{equation}
\end{theorem}

To deduce Theorem~\ref{th:classification}, take $\ell=g<h$ for even
$g$, and $h=g$, $\ell=g+1\le2g-2$ for odd $g$ and $r\ge3$.
For the graphs in Theorem~\ref{th:main}, equality in the common graph
inequality forces $W=1/2$ almost everywhere. When $\ell<h$, equality
in the strong inequality holds precisely for constant graphons.

\subsection{Proof outline}

Start with an $r$-chromatic graph $A$ and a bipartite graph $B$, each
with $k$ distinguished vertices called roots. Glue $M$ copies of $B$
to $A$ along the roots to form $F_M$. We arrange that the only short
cycles are one $C_\ell$ in each copy of $B$ and, if $h<\infty$, one $C_h$ in $A$.

As in the work of Kr\'a\v{l}, Volec and Wei~\cite{KVW}, the difficulty
is to keep the neighborhood of the constant graphons fixed as $M$
grows. Conditional on the root images, the edge products of the
pieces are independent. If $w$ and $f$ are their conditional means for
$A$ and $B$, then $t(F_M,W)=\E[wf^M]$, where $\E$ averages over the
root images. The tangent line to $x^M$ at $p^{e(B)}$ reduces the
problem to estimating a single difference,
\[
                 t(F_1,W)-p^{e(B)}t(A,W).
\]
In the expansion about $p$, all terms supported on $A$ cancel.
In particular, the odd cycle alone makes no contribution to the
difference. The even cycle contributes positively, and the tangent
line multiplies its contribution by $M$. When $h<\ell$, we still
have to control the odd cycle in $t(A,W)$. We do so by combining the
two colors and using the gain from the even cycles. This gives a
direct local estimate without invoking the local Sidorenko result of
Fox and Wei~\cite{FW}.

Away from constants, we sample the two parts of $B$ from sets $S,T$
and all of $A$ from $S$. The cost is exponential in $v(F_M)$, while the
gain is only linear in $M$. We compensate by repeatedly gluing two
copies of the graph along a set of distant vertices. Each step squares
the lower bound while using fewer than twice as many vertices.

Section~\ref{sec:construction} describes both gluing operations.
We derive the two density estimates in Sections~\ref{sec:one}
and~\ref{sec:local} and combine them in Section~\ref{sec:finish}.

\section{Two gluing operations}\label{sec:construction}

Fix $r,k,\ell,h$ as in Theorem~\ref{th:main}. Choose an integer
$L\ge 2\ell+1$, with $L\ge h$ if $h$ is finite. Call a cycle
\emph{short} if its length is at most $L$. A set of vertices is
\emph{separated} if every two distinct vertices in it are at distance
greater than $L$. Distances are measured in edges. The choice of
$2\ell+1$ will allow us to classify the connected subgraphs of
diameter at most $\ell$ in the proof of Lemma~\ref{lem:inc}.

\subsection{The two graphs}\label{sec:pieces}

We choose the roots and the cycle vertices before adding the cycle edges.

\begin{lemma}\label{lem:parts}
Fix an integer $s\ge2$. In the complete $s$-partite graph with $n$
vertices in each part, mark a fixed number of distinct vertices in
prescribed parts. For all sufficiently large $n$ there is a spanning
$k$-connected subgraph of chromatic number $s$ and girth greater than
$L$ in which the marked vertices form a separated set.
\end{lemma}

\begin{proof}
Retain each edge independently with probability $n^{-1+\beta}$, where
$\beta=1/(4L)$. All asymptotic statements in this proof are as
$n\to\infty$, with the other parameters fixed. For two given marks
the expected number of paths of length $j\le L$ between them is
$O(n^{-1+j\beta})$. The union of two distinct short cycles sharing a
vertex has at most $2L$ edges and more edges than vertices. Thus for
each of the finitely many possible isomorphism types of such a union,
the expected number of copies is $O(n^{-1+2L\beta})$. It follows that
with probability tending to one the marks are separated and all short
cycles are pairwise vertex-disjoint.

We show that, with probability tending to one, deleting any matching
preserves $k$-connectivity and chromatic number $s$.

For connectivity, fix two parts and a set of $j$ vertices in their
union, where $1\le j\le n$. If the set has $x$ vertices in one part and $y$ in
the other, the number of possible edges from the set to its complement
within these two parts is
\[
                     jn-2xy\ge jn-j^2/2\ge jn/2 .
\]
The expected number retained is at least $jn^\beta/2$. For large
$n$ this is at least $2kj$, so a Chernoff bound and a union bound
give a probability of at most
\[
                \sum_{j=1}^n (2n)^j\exp(-jn^\beta/16)=o(1)
\]
that some such set has at most $kj$ edges leaving it. This holds
simultaneously for all pairs of parts. Deleting a matching destroys
at most $j$ of these edges, and deleting fewer than $k$ vertices
outside the set destroys at most $(k-1)j$ more. A smallest component
of a disconnected graph on the two remaining parts would therefore
give a contradiction. Since every part still contains a vertex, the
whole graph remains connected.

For the chromatic number, any two subsets of distinct parts, each
of size at least $n/(s-1)$, have more than $n$ edges between them
with probability tending to one, simultaneously for all choices.
Indeed, the expected number of edges for each pair is at least
$n^{1+\beta}/(s-1)^2$, so a Chernoff bound suffices for the at most
$s^2 4^n$ pairs. At least one edge between each such pair survives
the deletion of any matching. In a proper $(s-1)$-coloring, choose
a most frequent color in each part. Two parts must have the same
chosen color, contradicting the surviving edge between the two
corresponding color classes.

Choose a realization with all these properties. Delete one edge
from each short cycle. The deleted edges form a matching, and
deletions cannot decrease distances. The original partition still
gives an $s$-coloring.
\end{proof}

Apply Lemma~\ref{lem:parts} with $s=r$. Mark $k$ vertices in one
part as roots $r_1,\ldots,r_k$. If $h$ is finite, mark $h$ further
vertices in parts prescribed by a proper $r$-coloring of $C_h$ and
add the edges of this cycle. Call the resulting graph $A$.
For $B$, apply the lemma with $s=2$. Mark $k$ roots in the left
part and $\ell$ further vertices alternately in the two parts.
Add the edges of the corresponding $C_\ell$ (Figure~\ref{fig:hosts}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,
  vertexdot/.style={circle,inner sep=0pt,minimum size=4.4pt,fill=ink},
  root/.style={vertexdot,fill=rust,minimum size=5pt},
  dist/.style={thin,densely dashed,black!56}]
\newcommand{\host}[2]{%
\path[draw=#1!75,line width=.7pt,fill=#1!4]
 (-3.13,.05) .. controls (-3.13,1.29) and (-1.37,1.19) .. (.04,1.13)
 .. controls (1.60,1.06) and (3.10,1.38) .. (3.10,0)
 .. controls (3.10,-1.38) and (1.60,-1.06) .. (.04,-1.13)
 .. controls (-1.37,-1.19) and (-3.13,-1.29) .. (-3.13,.05) -- cycle;
\node[text=#1] at (-2.59,0) {$#2$};
\draw[dist] (-1.55,.67)--(-1.55,-.67);
\foreach \a/\id in {1/1,-1/2}{
  \node[root] at (-1.55,.67*\a) {};
  \node[left,inner sep=2pt] at (-1.62,.67*\a) {\small $r_{\id}$};}
\node[font=\small,fill=#1!4,inner sep=1pt] at (-1.55,0) {$>L$};
\draw[dist] (-1.05,0)--(.71,0);
\draw[thin,black!56] (-1.05,-.13)--(-1.05,.13) (.71,-.13)--(.71,.13);
\node[font=\small,inner sep=1pt,above] at (-.17,.01) {$>L$};}
\begin{scope}
\host{ink}{A}
\begin{scope}[xshift=1.79cm]
\draw[ink,line width=.9pt] (90:.82)
 \foreach \i in {1,...,4} {-- ({90+72*\i}:.82)} --cycle;
\foreach \i in {0,...,4} \node[vertexdot] at ({90+72*\i}:.82) {};
\node[ink] at (0,0) {\small $C_5$};
\end{scope}
\end{scope}
\begin{scope}[xshift=7.18cm]
\host{pine}{B}
\begin{scope}[xshift=1.79cm]
\draw[pine,line width=.9pt] (90:.82)
 \foreach \i in {1,...,7} {-- ({90+45*\i}:.82)} --cycle;
\foreach \i in {0,...,3}{
 \node[vertexdot,fill=pine] at ({90+90*\i}:.82) {};
 \node[vertexdot,fill=white,draw=pine,line width=.85pt] at ({135+90*\i}:.82) {};}
\node[pine] at (0,0) {\small $C_8$};
\end{scope}
\end{scope}
\end{tikzpicture}
\caption{The marked vertices for $k=2$, $h=5$ and $\ell=8$.
Only the edges added to the two graphs are shown. Dashed segments
indicate distances greater than $L$. In $B$, the filled vertices
of the cycle lie in the same part as the roots.}
\label{fig:hosts}
\end{figure}

The added edges respect the original colorings. In each graph the
only short cycle, if any, is the one we added. Indeed, any other
cycle using an added edge contains a path of old edges between two
distinct marked vertices of the cycle. Such a path has length
greater than $L$. The same argument, applied up to the first visit
to the added cycle, shows that the roots are at distance greater
than $L$ from it and remain separated.

\subsection{Gluing at the roots}\label{sec:roots}

Write $R=\{r_1,\ldots,r_k\}$. For an integer $M\ge0$, form $F_M$
from $A$ and $M$ copies of $B$ by identifying the vertices with
the same root label and making no other identifications. In particular,
$F_0=A$. Let $a=e(A)$ and $b=e(B)$. Since the roots are independent,
\[
                         m_M\coloneqq e(F_M)=a+bM .
\]
Figure~\ref{fig:gluing} illustrates this operation and the one used
in the next subsection.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round]
\newcommand{\piece}[5]{%
\pgfmathsetmacro{\leftx}{#1-#2}
\pgfmathsetmacro{\rightx}{#1+#2}
\path[draw=#3,line width=.75pt,fill=#3!#4]
 (0,1.03) .. controls ({.47*\leftx},.88) and (\leftx,.77) .. (\leftx,0)
 .. controls (\leftx,-.77) and ({.47*\leftx},-.88) .. (0,-1.03)
 .. controls ({.47*\rightx},-.88) and (\rightx,-.77) .. (\rightx,0)
 .. controls (\rightx,.77) and ({.47*\rightx},.88) .. (0,1.03) -- cycle;
\node[inner sep=0pt,text=#3] at (#1,0) {#5};}
\newcommand{\joint}[2]{\filldraw[fill=rust,draw=white,line width=.5pt] (0,#1) circle (2.3pt);
\node[right=2pt,inner sep=2pt] at (0,{#1*1.12}) {\small $#2$};}
\begin{scope}
\piece{-2.4}{.70}{ink}{11}{$A$}
\piece{-.8}{.70}{pine}{6}{$B_1$}
\piece{.8}{.70}{pine}{6}{$B_2$}
\piece{2.4}{.70}{pine}{6}{$B_3$}
\joint{1.03}{r_1}\joint{-1.03}{r_2}
\end{scope}
\begin{scope}[xshift=7.2cm]
\piece{-1.47}{1.23}{ink}{7}{$J_1$}
\piece{1.47}{1.23}{ink}{7}{$J_2$}
\joint{1.03}{x}\joint{-1.03}{y}
\end{scope}
\end{tikzpicture}
\caption{Two ways to glue graphs. On the left, $A$ and three copies of $B$
share the roots $r_1,r_2$. On the right, two copies of $J$ share a
separated pair $\{x,y\}$. Each region represents one copy.}
\label{fig:gluing}
\end{figure}

The colorings of the pieces can be chosen to agree on $R$, and
$F_M$ contains $A$, so $\chi(F_M)=r$. After the deletion of fewer
than $k$ vertices, each piece is still connected and at least one
common root remains. A cycle using edges of different pieces
contains a path in one piece between distinct roots and hence has
length greater than $L$. Thus the short cycles of $F_M$ are exactly
the prescribed ones. Each is at distance greater than $L$ from $R$,
so any two of them are at distance greater than $L$ from each other.

\subsection{Doubling along a separated set}\label{sec:doubling}

We will need to restrict the images of vertices to two measurable
sets $S,T\subseteq[0,1]$ of positive measure, which may overlap.
Give each vertex of a graph $J$ one of two labels, \emph{left} and
\emph{right}. Write $t_{S,T}(J,W)$ for the expectation of the product
of the edge weights when the vertices are sampled independently,
the left vertices uniformly from $S$ and the right vertices uniformly
from $T$. Here uniform sampling means sampling with normalized
Lebesgue measure. In particular,
$t_{[0,1],[0,1]}(J,W)=t(J,W)$. In $F_M$ label every vertex of $A$
left and use the two parts of each copy of $B$ as its labels. The
labels agree at the roots. These labels specify sampling sets only.
In particular, both ends of each edge of $A$ are labeled left.

\begin{lemma}\label{lem:double}
For every integer $M\ge2k$ and every $D>0$ there are a labeled graph
$H$ of average degree at least $D$ and a positive integer $u$ such that
\[
 \chi(H)=r,\qquad \kappa(H)=k,\qquad
 \geve(H)=\ell,\qquad \godd(H)=h,
\]
and, for every graphon $W$ and all $S,T$ as above,
\begin{equation}\label{eq:double}
 e(H)=u m_M,\qquad
 t_{S,T}(H,W)\ge t_{S,T}(F_M,W)^u .
\end{equation}
\end{lemma}

\begin{proof}
Starting with $J=F_M$, glue two copies of $J$ by identifying
corresponding vertices of a separated set $Q$ of size at least $k$.
This is the two-copy case of the book construction of
Ko and~Lee~\cite[Lemma~2.1]{KoLee}. Denote the resulting graph by $J'$,
with the labels inherited from $J$. Since $Q$ is independent,
\[
            e(J')=2e(J),\qquad v(J')=2v(J)-|Q|.
\]
Let $f$ be the conditional expectation of the product of the edge
weights of $J$ given the images of the vertices in $Q$. Conditional
independence of the two copies gives
\begin{equation}\label{eq:square}
 t_{S,T}(J',W)=\E f^2\ge(\E f)^2=t_{S,T}(J,W)^2 .
\end{equation}

The graph $J'$ is $k$-connected since the two copies remain connected
and share a vertex after fewer than $k$ deletions. A cycle that changes
copies contains a path in one copy between distinct vertices of $Q$,
so it is longer than $L$. The map that folds both copies onto $J$
is a homomorphism and restricts to an isomorphism on each copy.
It follows that $\chi(J')=\chi(J)$ and that distances within either
copy are unchanged. Indeed, a shorter path in $J'$ would project to
a shorter walk in $J$. Thus doubling preserves both prescribed cycle
lengths, including $h=\infty$ when $r=2$.

Each doubling multiplies the average degree $2e(J)/v(J)$ by
\[
                       \left(1-\frac{|Q|}{2v(J)}\right)^{-1}.
\]
To make repeated use of this gain we first increase the order of $J$
while keeping its maximum degree bounded. We may increase $D$ to
an integer larger than the maximum degree of $F_M$. Put
$N=\sum_{i=0}^L(4D)^i$. In a graph of maximum degree at most $4D$,
every ball of radius $L$ contains at most $N$ vertices.

Choose one vertex on the prescribed cycle in each of $2k$ different
copies of $B$. These vertices form a separated set. Partition it
into two $k$-sets $Q_1,Q_2$ and double along $Q_1$. The two copies
of $Q_2$ together form a separated set of size $2k$ in the new graph.
Indeed, any path between the copies must first reach $Q_1$, which
is more than $L$ edges away. We can therefore repeat the operation,
using one copy of $Q_2$ for the next doubling and reserving the other.
No vertex used for an identification is used again in this stage.
Hence the maximum degree is at most twice the initial maximum degree.
Since the order changes from $v$ to $2v-k$ and $v>k$, we can continue
until $v(J)>2kN$.

Now suppose the average degree is less than $D$. More than half
the vertices have degree less than $2D$. Choose a maximal separated
set $Q$ among these vertices. The balls of radius $L$ about $Q$
cover all the candidates, so $|Q|>v(J)/(2N)>k$. Doubling along
$Q$ preserves the bound $4D$ on the maximum degree, since only
vertices of $Q$ double their degrees. It increases the average
degree by a factor of at least $(1-1/(4N))^{-1}$. We thus reach
average degree at least $D$ in finitely many steps.

Finally, the same ball bound gives a separated set of exactly $k$
vertices. Double once more along this set. Its deletion separates
the two nonempty sides, so the final graph $H$ has $\kappa(H)=k$.
After $j$ doublings, \eqref{eq:double} follows from \eqref{eq:square}
with $u=2^j$.
\end{proof}

\section{The effect of a single copy}\label{sec:one}

For a graphon $Z$ and a number $z\in[0,1]$ define
\begin{equation}\label{eq:increment}
 I_{S,T}(Z;z)=t_{S,T}(F_1,Z)-z^b t_{S,S}(A,Z).
\end{equation}
Thus $I_{S,T}(Z;z)$ measures the change in the density of $F_1$
when the weight on the edges of $B$ changes from $z$ to $Z$, with
weight $Z$ on the edges of $A$ throughout. We allow $z$ to differ
from the edge density of $Z$.

\begin{lemma}\label{lem:tangent}
For every $S,T,Z,z$ as above and every integer $M\ge1$,
\begin{equation}\label{eq:tangent}
 t_{S,T}(F_M,Z)\ge
 z^{bM}t_{S,S}(A,Z)+M z^{b(M-1)}I_{S,T}(Z;z).
\end{equation}
\end{lemma}

\begin{proof}
Sample $\bx=(x_1,\ldots,x_k)$ uniformly from $S^k$,
where $x_i$ is the image of $r_i$. Given $\bx$, let $w(\bx)$ and
$f(\bx)$ be the expected products of edge weights in $A$ and $B$,
respectively, under the sampling rule of Section~\ref{sec:doubling}.
The remaining vertices of distinct pieces are sampled independently.
Consequently,
\[
 t_{S,T}(F_M,Z)=\E[wf^M],\qquad
 I_{S,T}(Z;z)=\E[w(f-z^b)].
\]
By convexity, $f^M\ge z^{bM}+Mz^{b(M-1)}(f-z^b)$.
Multiply by $w\ge0$ and take expectations. Throughout the paper we
interpret a zeroth power as one.
\end{proof}

\subsection{Finding a rectangle}

By exchanging colors we may assume that $p\ge q$. Both benchmarks in
the definitions of commonness and strong commonness are then at most
$2p^{e(H)}$. It will therefore suffice, away from constants, to find
a large enough contribution from one color. This explains why we
compare both $W$ and $1-W$ with the same number $z=p$.

\begin{lemma}\label{lem:rect}
For every nonconstant graphon $W$ of density $p\ge1/2$, there are
measurable sets $S,T$ of positive measure and a choice
$Z\in\{W,1-W\}$ such that $I_{S,T}(Z;p)>0$.
\end{lemma}

\begin{proof}
If $W=0$ almost everywhere on $S^2$ for some set $S$ of positive
measure, take $T=S$ and $Z=1-W$. Then
$I_{S,S}(Z;p)=1-p^b>0$, since $p<1$.

Otherwise we claim that $t_{S,S}(K_j,W)>0$ for every $j\ge1$ and
every $S$ of positive measure. We argue by induction on $j$, the
case $j=1$ being immediate. Since $\int_{S^2}W>0$, the set
$S_x=\{y\in S:W(x,y)>0\}$ has positive measure for a set of
$x\in S$ of positive measure. For each such $x$, apply the induction
hypothesis to $K_{j-1}$ on $S_x$. All the factors joining the
other vertices to $x$ are positive there. Integrating over $x$
proves the claim. In particular, since the edge weights lie in $[0,1]$,
\begin{equation}\label{eq:Apositive}
                  t_{S,S}(A,W)\ge t_{S,S}(K_{v(A)},W)>0 .
\end{equation}

We next choose $S$ and $T$ so that the conditional density of $B$
exceeds $p^b$ uniformly in the root variables. Since $W$ is nonconstant,
the set on which $W>p$ has positive measure. By the Lebesgue
differentiation theorem it contains a Lebesgue point off the diagonal
in $(0,1)^2$. Let $w_0$ be the value of $W$ there, and choose
$\varepsilon>0$ so that $w_0^b-b\varepsilon>p^b$. On a sufficiently
small square $S_0\times T$ centered at this point, the mean of
$|W-w_0|$ is less than $\varepsilon/2$ and the intervals $S_0,T$
are disjoint. Write $|S|$ for the Lebesgue measure of a set $S$.
As in Figure~\ref{fig:sampling}, retain the rows
\[
        S=\left\{x\in S_0:\frac1{|T|}\int_T|W(x,y)-w_0|\dd y
                                     \le\varepsilon\right\}.
\]
Then $|S|\ge |S_0|/2$ by Markov's inequality.

Fix the root variables in $S$. For each edge of $B$ its right
endpoint is uniform in $T$. Its left endpoint is either a fixed
root in $S$ or an independent uniform point of $S$. Thus the
conditional mean absolute error in replacing that edge weight by
$w_0$ is at most $\varepsilon$. Replacing the factors one at a time
and bounding the others by one gives $f(\bx)\ge w_0^b-b\varepsilon$
for almost every $\bx\in S^k$. Hence, by \eqref{eq:Apositive},
\[
 I_{S,T}(W;p)\ge (w_0^b-b\varepsilon-p^b)t_{S,S}(A,W)>0 .
 \qedhere
\]
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
\begin{scope}
 \path[fill=pine!9] (0,0) rectangle (2.6,2.6);
 \foreach \a/\b in {.45/.70,1.53/1.67,1.98/2.19}{
    \path[fill=rust!21] (0,\a) rectangle (2.6,\b);
    \draw[rust,thin] (0,{(\a+\b)/2})--(2.6,{(\a+\b)/2});}
 \draw[pine,semithick] (0,0) rectangle (2.6,2.6);
 \node[above] at (1.3,2.6) {$T$};
 \node[left] at (0,1.3) {$S_0$};
 \node[font=\small,text=pine] at (1.3,1.11) {$|W-w_0|$};
\end{scope}
\draw[->,ink,semithick] (3,1.3)--(6.34,1.3);
\node[above,text=ink] at (4.67,1.39) {Retain rows in $S$};
\begin{scope}[xshift=6.95cm]
 \path[draw=ink,fill=ink!11,semithick] (0,.68) rectangle (1.92,2.6);
 \path[draw=pine,fill=pine!10,semithick] (2.05,.68) rectangle (4.65,2.6);
 \node[above] at (.96,2.6) {$S$};
 \node[above] at (3.35,2.6) {$T$};
 \node[left] at (0,1.64) {$S$};
 \node[ink] at (.96,1.64) {$A$};
 \node[pine] at (3.35,1.64) {$B$};
 \foreach \y/\i in {1.02/2,2.26/1}{
    \node[left,text=rust] at (0,\y) {$x_{\i}$};
    \draw[rust,densely dotted] (0,\y)--(4.65,\y);
    \fill[rust] (0,\y) circle (1.5pt);}
 \node[below,ink] at (.96,.6) {$S\times S$};
 \node[below,pine] at (3.35,.6) {$S\times T$};
\end{scope}
\end{tikzpicture}
\caption{The sampling sets for two roots. Removing the shaded rows
on the left gives $S$. On the right, both graphs use the same
root variables $x_1,x_2$. We need positive density for $A$ on
$S^2$ and a uniform lower bound for the conditional density of
$B$ on $S\times T$.}
\label{fig:sampling}
\end{figure}

\subsection{Uniformity away from constants}

The rectangle and the gain in Lemma~\ref{lem:rect} depend on $W$.
Compactness gives uniform lower bounds on their sizes. The important
point is that we apply compactness to the two fixed graphs in
\eqref{eq:increment}, before choosing $M$.

\begin{proposition}\label{prop:far}
For every $\eta>0$ there is a $\delta\in(0,1]$ such that, for every
graphon $W$ with $p\ge1/2$ and $\D_\ell(W)\ge\eta$, there are
measurable sets $S,T$ of measure at least $\delta$ and a choice
$Z\in\{W,1-W\}$ satisfying
\begin{equation}\label{eq:far}
                 t_{S,T}(F_M,Z)\ge M\delta\,p^{m_M}
                  \qquad\text{for every integer }M\ge1 .
\end{equation}
\end{proposition}

\begin{proof}
Recall that the \emph{cut norm} of a kernel $U$ is
$\norm{U}_{\cut}=\sup_{X,Y}|\int_{X\times Y}U|$, where $X,Y$ range
over measurable subsets of $[0,1]$. For fixed $S,T$ and
$\alpha=\min\{|S|,|T|\}>0$, any labeled graph $J$ and any graphons
$Z,Z'$ satisfy
\begin{equation}\label{eq:count}
 |t_{S,T}(J,Z)-t_{S,T}(J,Z')|
       \le e(J)\alpha^{-2}\norm{Z-Z'}_{\cut}.
\end{equation}
Indeed, for $0\le f,g\le1$, writing $f$ and $g$ as integrals of
indicators of their level sets gives
$\big|\int U(x,y)f(x)g(y)\dd x\dd y\big|\le\norm{U}_{\cut}$.
Now replace the edge factors one at a time and fix the variables
outside the edge being changed. Since $J$ is simple, the other
factors involving its endpoints separate into a function of each
endpoint. Including the two sampling densities bounds each function
by $\alpha^{-1}$. Applying the preceding inequality and integrating
the remaining variables proves \eqref{eq:count}.

It suffices to find $\delta>0$ such that we can achieve
\[
                \min\{|S|,|T|,I_{S,T}(Z;p)\}\ge\delta .
\]
Otherwise, for each $i\ge1$ take a counterexample $W_i$ of density
$p_i\ge1/2$ with $\D_\ell(W_i)\ge\eta$ for $\delta=1/i$.
By the graphon compactness theorem~\cite[Theorem~9.23]{Lovasz},
after passing to a subsequence and relabeling the $W_i$ by
measure-preserving bijections of $[0,1]$, we have
$\norm{W_i-W}_{\cut}\to0$ for some graphon $W$. The counterexample
property is invariant under relabeling, since we may transport
$S,T$ by the same bijection.

By \eqref{eq:count} with $S=T=[0,1]$, we have $p_i\to p=\int W$
and $\D_\ell(W_i)\to\D_\ell(W)$. Indeed, $\int d_W^2$ is the
density of the two-edge path, and expanding $t(C_\ell,W-p)$
expresses it as a polynomial in ordinary homomorphism densities.
Thus $p\ge1/2$ and $\D_\ell(W)\ge\eta$, so $W$ is nonconstant.
Take $S,T,Z$ from Lemma~\ref{lem:rect} for $W$ and make the same
choice of color $Z_i$ for $W_i$. With these sets fixed,
\eqref{eq:count} gives
\[
             I_{S,T}(Z_i;p_i)\longrightarrow I_{S,T}(Z;p)>0 ,
\]
a contradiction. Finally, \eqref{eq:tangent} gives
$t_{S,T}(F_M,Z)\ge M\delta p^{b(M-1)}\ge M\delta p^{m_M}$.
\end{proof}

\section{Graphons close to a constant}\label{sec:local}

In this section all vertices are sampled uniformly from $[0,1]$.
For a graphon $Z$ of density $s$, put
\[
 U=Z-s,\qquad I(Z)=t(F_1,Z)-s^b t(A,Z).
\]
Thus $I(Z)$ is \eqref{eq:increment} with $S=T=[0,1]$ and $z=s$.
We will show that, near a constant, the main contributions to $I(Z)$
come from stars and the prescribed even cycle. Together they control
$\D_\ell(Z)$.

\subsection{Paths and cycles}\label{sec:paths}

Let $T_U$ be the integral operator on $L^2[0,1]$ given by
$(T_Uf)(x)=\int_0^1U(x,y)f(y)\dd y$. Write $\norm{\cdot}_2$ for
the $L^2$ norm on the interval or the square as appropriate, and let
$\lambda=\norm{T_U}_{\op}=\sup_{\norm f_2=1}\norm{T_U f}_2$.
With $\one$ denoting the constant function one, set
\[
 d=T_U\one=d_Z-s,\qquad \V=\norm d_2^2,\qquad
 P=t(C_\ell,U),\qquad \D=\D_\ell(Z)=\V+P .
\]
Passing from $Z$ to $1-Z$ negates $U$ and $d$ and leaves
$\lambda,\V,P$ and $\D$ unchanged.

For $i\ge1$ let $U_i$ be the kernel of $T_U^i$. Equivalently,
$U_i(x,y)$ is the integral along a path of length $i$ with endpoints
fixed at $x,y$. Thus $U_1=U$ and
\[
 U_{i+1}(x,y)=\int_0^1 U_i(x,z)U(z,y)\dd z,\qquad
 \norm{U_{i+1}}_2\le\lambda\norm{U_i}_2 ,
\]
where the inequality follows by applying $T_U$ to each row.
Since $0\le Z\le1$, Cauchy--Schwarz gives
$\lambda^2\le\norm U_2^2=\int Z^2-s^2\le s(1-s)\le1/4$.
Splitting $C_\ell$ into two paths of equal length yields
\begin{equation}\label{eq:path}
 \lambda^\ell\le P=\norm{U_{\ell/2}}_2^2\le\lambda^{\ell-2},
 \qquad \V\le\lambda^2,\qquad \D\le2\lambda^2\le\tfrac12 .
\end{equation}
For the first inequality use self-adjointness and
$\lambda^i=\norm{T_U^i}_{\op}\le\norm{U_i}_2$.
The norm identity follows from $\norm{T^2}_{\op}=\norm T_{\op}^2$
for self-adjoint $T$, first for powers of two and then for all
powers by submultiplicativity. In particular, $P=0$ implies $T_U=0$,
so $U$ integrates to zero on every measurable rectangle and hence
vanishes almost everywhere.

Splitting $C_j$ into paths of lengths $\ell/2$ and $j-\ell/2$
gives, for $j\ge\ell$,
\begin{equation}\label{eq:long}
 |t(C_j,U)|\le\norm{U_{\ell/2}}_2\norm{U_{j-\ell/2}}_2
                  \le\lambda^{j-\ell}P .
\end{equation}
For $j\ge3$ fix the image of one vertex of $C_j$ at $x$ and integrate
over the others. The resulting rooted density is
\[
                   c_j(x)=\int_0^1 U(x,y)U_{j-1}(y,x)\dd y .
\]
Cauchy--Schwarz in $y$, followed by integration in $x$, gives
\begin{equation}\label{eq:rootcycle}
 \norm{c_j}_2^2\le \norm{U_{j-1}}_2^2
        =t(C_{2j-2},U)\le \lambda^{2j-2-\ell}P
                       \qquad(2j-2\ge\ell),
\end{equation}
since $|U|\le1$. In particular, $\norm{c_\ell}_2\le\lambda\sqrt P$
because $\ell\ge4$. For finite $h$ we obtain
$|t(C_h,U)|\le\norm{c_h}_2\le\sqrt P$. This last application is the
only place we need $\ell\le2h-2$. Figure~\ref{fig:paths} illustrates
the boundary case.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,
 point/.style={circle,fill=ink,inner sep=0pt,minimum size=4pt},
 endpt/.style={point,fill=rust,minimum size=4.8pt}]
\newcommand{\arcpath}[2]{%
 \draw[#2,line width=.95pt] (-1.48,0)--(-1,{.68*#1})--(0,{.93*#1})
                        --(1,{.68*#1})--(1.48,0);
 \foreach \a/\b in {-1/.68,0/.93,1/.68}
             \node[point,fill=#2] at (\a,{\b*#1}) {};}
\newcommand{\drawvertices}{%
 \node[endpt,label=left:{$x$}] at (-1.48,0) {};
 \node[endpt,label=right:{$y$}] at (1.48,0) {};}
\begin{scope}
\arcpath{1}{ink}
\draw[rust,line width=.9pt] (-1.48,0)--(1.48,0);
\node[below,text=rust] at (0,0) {\small $U(x,y)$};
\node[text=ink] at (0,.47) {\small $U_4(x,y)$};
\drawvertices
\node at (0,-1.43) {$\displaystyle\int_0^1 c_5(x)^2\dd x$};
\end{scope}
\begin{scope}[xshift=7.18cm]
\arcpath{1}{ink}\arcpath{-1}{pine}
\drawvertices
\node[text=ink] at (0,.47) {\small $U_4(x,y)$};
\node[text=pine] at (0,-.47) {\small $U_4(x,y)$};
\node at (0,-1.43) {$\norm{U_4}_2^2=t(C_8,U)$};
\end{scope}
\node at (3.59,-1.43) {$\le$};
\draw[->,line width=.6pt,ink] (2.27,0)--(4.91,0);
\node[above,font=\small,ink] at (3.59,.05) {Cauchy--Schwarz};
\end{tikzpicture}
\caption{The case $h=5$ and $\ell=8$ of \eqref{eq:rootcycle}.
For fixed $x$, apply Cauchy--Schwarz in $y$ to the edge $xy$
and the four-edge path. Since $|U|\le 1$, only the squared path
kernel remains. Two such paths with common endpoints form $C_8$.}
\label{fig:paths}
\end{figure}

\subsection{The contribution of one copy}\label{sec:gain}

If $h<\ell$, the term contributed by the $h$-cycle alone can be
of order $\sqrt P$. We set it aside until we combine the colors.
For each integer $M\ge0$ define
\begin{equation}\label{eq:rem}
 R_M(Z)=t(F_M,Z)-s^{m_M}-
 \begin{cases}
 0,&\ell<h,\\
 s^{m_M-h}t(C_h,U),&h<\ell .
 \end{cases}
\end{equation}
The subtracted terms for $F_M$ are $s^{bM}$ times those for $A$.
In particular, $I(Z)=R_1(Z)-s^bR_0(Z)$.

\begin{lemma}\label{lem:inc}
There are constants $C,c,\eta>0$ depending only on $A$ and $B$ such that
\begin{align}
 |R_0(Z)|+|I(Z)|&\le C\D &&\text{for every graphon }Z,\label{eq:coarse}\\
 I(Z)&\ge c\D &&\text{if }s\ge1/4\text{ and }\D\le\eta.\label{eq:gain}
\end{align}
\end{lemma}

\begin{proof}
For $J=A$ or $F_1$, expand each edge factor as $s+U$. A nonempty
set of edges on which we choose $U$ contributes
$s^{e(J)-e(K)}t(K,U)$, where $K$ consists of these edges and their
endpoints. In $I(Z)$ precisely the terms using at least one edge
of $B$ survive. All implicit constants in this proof depend only
on $A,B$.

\smallskip
\noindent\emph{Long paths.}
If $K$ contains an induced path of length $i$, then
$|t(K,U)|\le\lambda^i$. Indeed, fix the variables off the path.
The remaining factors other than the path edges give a scalar and
one weight at each path vertex, all of absolute value at most one.
The path integral alternates applications of $T_U$ with multiplication
by these weights. With additional functions $f,g$ at its endpoints,
its absolute value is therefore at most $\lambda^i\norm f_2\norm g_2$.
In particular, if $K$ is connected and has diameter greater than
$\ell$, a segment of a shortest path gives
\[
                 |t(K,U)|\le\lambda^{\ell+1}\le\lambda P .
\]

\noindent\emph{Small diameter.}
Suppose $K$ is connected and has diameter at most $\ell$. A breadth-first
spanning tree of $K$ has depth at most $\ell$, so each non-tree edge
gives a distinct cycle of length at most $2\ell+1\le L$. The only
short cycles in $F_1$ are the prescribed ones, and any two of them
are more than $L$ apart. Thus $K$ is a tree or consists of one
prescribed cycle with possibly some trees attached. Moreover, if
$K$ uses an edge of $B$, it cannot meet the prescribed cycle of $A$.

A single edge has density zero since $\int U=0$. A star with
$i\ge2$ edges has density $\int d^i$, of absolute value at most $\V$
since $|d|\le1$.
For any other tree, integrate out the two leaves at the ends of a
longest path. Their distinct neighbors each acquire the weight $d$.
Applying the path bound between these neighbors gives at most
$\lambda\V$ in absolute value.

Consider now a cycle $C_j$ with trees attached. At each cycle vertex
with a nontrivial attachment, integrating the attached trees gives a
function bounded in absolute value by one and of $L^2$ norm at most
$\sqrt\V$. To see the latter bound, follow a path from a leaf to the
cycle, first integrating all branches off this path. Integrating the
leaf gives $d$, and each subsequent step is an $L^2$ contraction.
If at least two cycle vertices carry attachments, take a shortest arc
between two of them. It is an induced path. The endpoint weights have
$L^2$ norm at most $\sqrt\V$, so the path bound gives $\lambda\V$.
If just one vertex carries attachments, Cauchy--Schwarz gives the bound
$\sqrt\V\norm{c_j}_2$. By \eqref{eq:rootcycle} this is at most $\D/2$
when $j=h$ and at most $\lambda\D/2$ when $j=\ell$.

By \eqref{eq:long}, a cycle of length at least $\ell$ with no
attachments contributes at most $P$ in absolute value. Thus every
connected term is $O(\D)$ except possibly the $h$-cycle alone when
$h<\ell$. In that case its density is at most $\sqrt P\le\lambda$
in absolute value. There is only one such cycle in $F_1$, so a
disconnected $K$ has at least one component of density $O(\D)$
and another of density $O(\lambda)$, by \eqref{eq:path}.
Densities multiply over components, and all remaining factors are
bounded in absolute value by one. Hence every disconnected term is
$O(\lambda\D)$. The exceptional connected term was removed in
$R_0$ and cancels in $I(Z)$. Summing over the finitely many edge
sets proves \eqref{eq:coarse}.

\smallskip
\noindent\emph{Summing the stars.}
For $I(Z)$ the preceding estimates leave only stars and the prescribed
$\ell$-cycle up to an error of order $\lambda\D$. The individual
star densities can have either sign. We sum them according to their
centers. Assume $s\ge1/4$, put $y=d_Z/s=1+d/s$, and let
$\mu_i=\int_0^1 y^i$ for $i\ge0$. Since $y\ge0$ and $\mu_1=\mu_0=1$,
\[
              \mu_{i+1}-\mu_i=\int_0^1(y-1)(y^i-1)\ge0 .
\]
For $v\in V(B)$ let $i_v,j_v$ be its degrees in $A,B$, respectively,
with $i_v=0$ if $v\notin V(A)$. The binomial theorem gives
\begin{equation}\label{eq:stars}
 I(Z)=s^{a+b-\ell}P+
 s^{a+b}\sum_{v\in V(B)}(\mu_{i_v+j_v}-\mu_{i_v})
             +O(\lambda\D).
\end{equation}
Indeed, the coefficient of $\int d^i$ in the star sum at $v$ is
\[
 s^{a+b-i}\left(\binom{i_v+j_v}{i}-\binom{i_v}{i}\right),
 \qquad 1\le i\le i_v+j_v ,
\]
where a binomial coefficient is zero if its lower index exceeds its
upper index. The difference of binomial coefficients counts the
$i$-sets of edges incident with $v$ that use at least one edge of $B$.
Single edges integrate to zero, and every larger star has a unique center.

Each difference of moments in \eqref{eq:stars} is nonnegative.
At a vertex of the prescribed $\ell$-cycle we have $i_v=0$ and
$j_v\ge2$, so this difference is at least $\mu_2-1=\V/s^2$.
Consequently
\[
              I(Z)\ge s^{a+b-\ell}P+s^{a+b-2}\V-O(\lambda\D).
\]
Both coefficients are bounded below by a positive constant depending
only on $A,B$. Since $\lambda\le\D^{1/\ell}$ by \eqref{eq:path},
choosing $\eta$ sufficiently small proves \eqref{eq:gain}.
\end{proof}

\subsection{Combining the two colors}

We now choose $M$ large enough that the gain from the copies of $B$
absorbs the error from $A$. We do this before doubling, so the choice
of $M$ must work for every exponent $u$ in \eqref{eq:double}.

\begin{proposition}\label{prop:local}
Let $\eta$ be as in Lemma~\ref{lem:inc}. For all sufficiently large
integers $M$, every integer $u\ge1$ and every graphon $W$ with
$\D_\ell(W)\le\eta$, inequality \eqref{eq:main} holds with left-hand
side $t(F_M,W)^u+t(F_M,1-W)^u$ and $m=u m_M$.
\end{proposition}

\begin{proof}
By symmetry assume $p\ge q$. Put $n=m_M$, $X=t(F_M,W)$ and
$Y=t(F_M,1-W)$. Write $\D=\D_\ell(W)$ and $P=t(C_\ell,W-p)$.
For either color $Z$ of density $s$, \eqref{eq:tangent} and
\eqref{eq:rem} give
\[
       R_M(Z)\ge s^{b(M-1)}\bigl(MI(Z)+s^bR_0(Z)\bigr).
\]
By Lemma~\ref{lem:inc}, for $M\ge 2C/c$ the expression in parentheses
is at least $cM\D/2$ if $s\ge1/4$ and at least $-2CM\D$ in all cases.
If $q<1/4$, then $q/p\le1/3$, so the possible loss from the second
color is at most $2CM\D\,p^{b(M-1)}3^{-b(M-1)}$. Thus, for all
sufficiently large $M$, with $c_0=c/4$ we have
\begin{equation}\label{eq:both}
 R_M(W)\ge c_0 M p^n\D,\qquad
 R_M(W)+R_M(1-W)\ge c_0 M p^n\D ,
\end{equation}
where we used $p^{b(M-1)}\ge p^n$.

\smallskip
\noindent\emph{Case $\ell<h$.}
Take $c_0M\ge1$. By \eqref{eq:both}, both $X-p^n$ and
$X+Y-p^n-q^n$ are at least $p^n\D$. Applying the tangent inequality
for $x^u$ at $p^n$ and $q^n$, respectively, and writing $w=n(u-1)$,
we obtain
\begin{align*}
 X^u+Y^u-p^{nu}-q^{nu}
 &\ge u\bigl((p^w-q^w)(X-p^n)+q^w(X+Y-p^n-q^n)\bigr)\\
 &\ge u p^{nu}\D\ge 2^{-nu}\D .
\end{align*}

\noindent\emph{Case $h<\ell$.}
Set $G=p^n+q^n-2^{1-n}$. The two centered kernels are $W-p$ and
$-(W-p)$. Since $h$ is odd, their $C_h$-densities have opposite signs,
so \eqref{eq:rem} gives
\[
 X+Y-2^{1-n}
 =G+(p^{n-h}-q^{n-h})t(C_h,W-p)+R_M(W)+R_M(1-W).
\]
The odd terms cancel when $p=q$. Otherwise, we use part of $G$
to absorb their sum. Since $n>h$ and $q\le p$, we have
\[
 0\le p^{n-h}-q^{n-h}
     =p^{-h}\bigl(p^n-p^h q^{n-h}\bigr)
     \le p^{-h}(p^n-q^n).
\]
By convexity, $p^{n/2}+q^{n/2}\ge2^{1-n/2}$, whence
\[
 (p^{n/2}-q^{n/2})^2
 =2(p^n+q^n)-(p^{n/2}+q^{n/2})^2\le 2G .
\]
Thus $p^n-q^n\le 2p^{n/2}\sqrt{2G}$. Combining this bound with
$p^{-h}\le2^h$ and $|t(C_h,W-p)|\le\sqrt P$ from \eqref{eq:rootcycle}
gives
\[
 |(p^{n-h}-q^{n-h})t(C_h,W-p)|
 \le 2^{h+1}\sqrt{2G p^n P}
 \le \tfrac12 G+2^{2h+2}p^n P .
\]
Choose $M$ so that $c_0M\ge2^{2h+2}+1$. As $P\le\D$, \eqref{eq:both}
gives
\[
 X+Y-2^{1-n}\ge\tfrac12 G+p^n\D
             \ge 2^{-n}\bigl(\D+(p-\tfrac12)^2\bigr),
\]
where the binomial theorem gives
$G\ge 2^{3-n}\binom n2(p-\tfrac12)^2$.
Applying the tangent inequality for $x^u$ at $2^{-n}$ to both colors
now gives
\[
 X^u+Y^u-2^{1-nu}
 \ge u\,2^{-n(u-1)}(X+Y-2^{1-n})
 \ge 2^{-nu}\bigl(\D+(p-\tfrac12)^2\bigr).
 \qedhere
\]
\end{proof}

\section{Completing the proof}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Fix $A,B$ as in Section~\ref{sec:pieces}. Take $\eta$ from
Lemma~\ref{lem:inc} and then $\delta$ from Proposition~\ref{prop:far}
for this $\eta$. Neither constant depends on $M$. Choose $M\ge2k$
large enough for Proposition~\ref{prop:local} and for $M\delta\ge6$.
We can now choose a lower bound $D$ on the average degree so large that
\[
                           \delta^{2m_M/D}\ge\tfrac12 .
\]
Apply Lemma~\ref{lem:double} with these $M,D$ to obtain $H$ and $u$.
Then $H$ has the prescribed parameters and $m=e(H)=u m_M$.

Let $W$ be a graphon and assume by symmetry that $p\ge1/2$.
If $\D_\ell(W)\le\eta$, then \eqref{eq:double} with $S=T=[0,1]$ gives
\[
 t(H,W)+t(H,1-W)\ge t(F_M,W)^u+t(F_M,1-W)^u .
\]
Proposition~\ref{prop:local} now gives \eqref{eq:main}.

If $\D_\ell(W)>\eta$, take $S,T,Z$ from Proposition~\ref{prop:far}.
In the integral for $t(H,Z)$, the probability that all vertices fall
in their prescribed sets is at least $\delta^{v(H)}$. Since the
integrand is nonnegative and $v(H)\le2u m_M/D$, we obtain
\begin{align*}
 t(H,Z)&\ge \delta^{v(H)}t_{S,T}(H,Z)
          \ge\delta^{v(H)}t_{S,T}(F_M,Z)^u\\
       &\ge\bigl(\delta^{2m_M/D}M\delta\bigr)^u p^m
          \ge 3p^m .
\end{align*}
Both $p^m+q^m$ and $2^{1-m}$ are at most $2p^m$. The surplus is
therefore at least $p^m\ge2^{-m}$. Since
$\D_\ell(W)+(p-\tfrac12)^2\le3/4$ by \eqref{eq:path}, this proves
\eqref{eq:main} in the remaining case.
\end{proof}

\begin{samepage}
\section*{Declaration on the use of AI}

This project began in August 2026, when the authors observed, with
the assistance of ChatGPT-5.6 Sol, that the construction of
Kr\'a\v{l}, Volec and Wei~\cite{KVW} also yields strongly common
graphs of arbitrarily large chromatic number. In October 2026, with
the assistance of ChatGPT-6 Sol, the authors obtained common graphs
with prescribed girth, chromatic number and vertex connectivity.
In December 2026, the authors further discussed with ChatGPT-6.3 Astra the constructions and modified the prompt. Then ChatGPT-6.3 surprisingly extended this result to strongly common graphs of prescribed even girth greatly simplified the previous construction.
\par\nopagebreak[4]
The authors used these systems to explore proof strategies, generate
some of the proofs, prepare the figures, refine the exposition and
carry out a formal verification of the existence results in Lean.
The authors take full responsibility for the correctness of all
results and proofs in this paper.
\end{samepage}

\end{document}